\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue,pdftitle={Weak-Loss Spectral Threshold of an Active Boundary Oscillator},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Weak-Loss Spectral Threshold of an Active Boundary Oscillator}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A passive finite wave layer can have divergent driven impedance at the bare
frequency of an attached oscillator without supplying a large stability
margin to the coupled system. For a unit scalar layer with weak bulk
loss $\eta$ and an active unit boundary mass, we determine the threshold
for the entire energy-generator spectrum. The critical gain is
$\gamma_H=\eta(c_*+\beta\eta^2+O(\eta^4))$, where the second
conservative mode uniquely determines $c_*$ and $\beta<0$.
The fixed gain ray $\gamma=c_*\eta$ is unstable at cubic
order, whereas the real passive impedance at the bare frequency
grows as $1/\eta$. The proof includes uniform exclusion of
high-frequency instability and exact rational enclosures,
without a modal truncation. The conclusion concerns the specified
linear scalar model, not stellar dynamics or semigroup decay.
\end{abstract}

\section{Model and result}
A prescribed real-frequency response is not necessarily a stability
criterion for a dynamical coupling. We consider a scalar wave layer of
unit length and speed, welded to a unit mass with spring constant
$a=\pi^2/4$. The bulk damping is $2\eta>0$ and the active boundary gain
is $2\gamma$, with $\gamma=c\eta$, $c\ge0$:
\begin{equation}\label{model}
 u_{tt}+2\eta u_t-u_{xx}=0,\quad 0<x<1,\quad u_x(1,t)=0,
 \qquad X=u(0,t),\qquad X''-2c\eta X'+aX=u_x(0,t).
\end{equation}
Integration by parts gives the actual energy and its derivative,
\begin{equation}\label{en}
 2E=\norm{u_t}_2^2+\norm{u_x}_2^2+|X'|^2+a|X|^2,\qquad
 E'=2\gamma|X'|^2-2\eta\norm{u_t}_2^2.
\end{equation}
The traction signs make the work at the weld cancel. We use time
dependence $e^{st}$, and call the spectrum strictly stable if its
spectral abscissa (supremum of real parts) is negative.

\begin{theorem}\label{thm}
Let $k_n>0$ be the conservative frequencies in increasing order,
the roots of $(a-k^2)\cos k-k\sin k=0$, and put
\[
 I_n=\int_0^1\frac{\cos^2(k_n(1-x))}{\cos^2 k_n}\,dx,
 \qquad c_*=\min_{n\ge1}I_n=I_2.
\]
The minimum is unique, with
$2.2715748<k_2<2.2715749$ and $0.941634<c_*<0.941636$.
For each fixed $c\ge0$ and sufficiently small $\eta>0$, the continued
second conservative pair attains the spectral abscissa. Below $c_*$
the abscissa is bounded above by $-\kappa(c)\eta$ for some
$\kappa(c)>0$; above $c_*$ it is positive.

In a fixed neighborhood of $c_*$, the unique marginal curve separating
a strictly stable spectrum from one unstable conjugate pair is
\begin{equation}\label{curve}
 c_H(\eta)=c_*+\beta\eta^2+O(\eta^4),\qquad
 \beta=2k_2^2\left(\frac{G''(-k_2^2)^2}{1+c_*}
                       -\frac{G'''(-k_2^2)}{3}\right)<0,
 \quad G(w)=\sqrt w\tanh\sqrt w .
\end{equation}
On this curve exactly the second pair is imaginary. The fixed ray $c=c_*$
has abscissa $-\beta\eta^3/(1+c_*)+O(\eta^5)>0$. Exact enclosures are
\[
 -0.694795<\beta<-0.694792,\qquad
 0.3578386<-\beta/(1+c_*)<0.3578400 .
\]
The passive driving-point impedance at the bare frequency
$\omega_0=\pi/2$ satisfies $\Rea Z_\eta(\omega_0)=1/\eta+O(\eta)$.
Direct balance of this resistance with $2\gamma$ predicts
$\gamma\sim1/(2\eta)$, whereas the actual threshold is
$\gamma_H=\eta c_H\sim c_*\eta$.
\end{theorem}

\section{Energy generator and conservative modes}
Take $H=L^2(0,1)\oplus\mathbb C$ with the unit mass norm, and set
$V=\{(u,u(0)):u\in H^1(0,1)\}$. The stiffness form
$q(U,U)=\norm{u'}_2^2+a|u(0)|^2$ is closed and coercive:
integrating $u'$ from zero bounds $\norm u_2$ by $|u(0)|+\norm{u'}_2$.
The form domain is dense in $H$ by interior approximations and a
triangular endpoint lift of shrinking width. Its embedding into $H$
is compact by Rellich. Integration by parts identifies its associated
positive self-adjoint operator as
\[
 L(u,X)=(-u'',aX-u'(0)),\qquad
 D(L)=\{(u,u(0)):u\in H^2(0,1),\ u'(1)=0\}.
\]
Indeed interior test functions give $u''\in L^2$, and independent
endpoint test values give the natural Neumann condition and the stated
boundary component. The inverse of $L$ is compact. On the energy space
$V\oplus H$ the generator is
\[
 \mathcal A_{\eta,c}=\begin{pmatrix}0&1\\-L&-D\end{pmatrix},\qquad
 D=2\eta\operatorname{diag}(1,-c),\qquad
 D(\mathcal A)=D(L)\oplus V.
\]
The lossless operator is unitarily equivalent under
$(U,W)\mapsto(L^{1/2}U,W)$ to the skew-adjoint matrix with
off-diagonal entries $L^{1/2}$ and $-L^{1/2}$; its resolvent is
compact by the spectral decomposition of $L$.
The damping is a bounded perturbation, so a large positive-real
resolvent point persists by a Neumann series and retains compactness.
The resolvent identity extends compactness to all resolvent points.
All finite spectral points are therefore isolated eigenvalues of
finite algebraic multiplicity.

For a genuine mode set $w=s(s+2\eta)$ and $z^2=w$. The Neumann end
implies $u(x)=A\cosh(z(1-x))$, valid also at $z=0$. The weld and
oscillator give the entire characteristic determinant
\begin{equation}\label{det}
 F(s;\eta,c)=(s^2-2c\eta s+a)\cosh z+z\sinh z.
\end{equation}
Both hyperbolic expressions are even, so there is no square-root branch
ambiguity. Every zero yields a mode and every eigenvalue is a zero.
If $\cosh z=0$, then $z\sinh z\ne0$ and $F\ne0$. Equivalently,
$X=0$ would force $u'(0)=0$ and thus $u=0$. At $s=0,-2\eta$
the determinant is respectively $a,a+4(1+c)\eta^2$, both positive.
We may normalize each genuine mode by $X=1$. Away from poles,
\begin{equation}\label{Q}
 Q(s;\eta,c)=s^2-2c\eta s+a+G(s(s+2\eta))=0.
\end{equation}
We use \eqref{det}, not its divided form, for limits of moving zeros.

At $\eta=0$ positivity of $L$ gives pairs $\pm ik_n$.
The function $f(k)=a-k^2-k\tan k$ strictly decreases on each
pole-free positive interval since
$(k\tan k)'=(k+\sin k\cos k)/\cos^2 k>0$.
The first interval $(0,\pi/2)$ has a single root. For $n\ge2$
each interval $((n-3/2)\pi,(n-1/2)\pi)$ has one root by the
opposite limits at the poles, lying below $(n-1)\pi$ where $f<0$.
All roots are simple. Direct integration and substitution of the root
identity give
\begin{equation}\label{I}
 I_n=\tfrac12(\sec^2 k_n+\tan k_n/k_n)
    =\tfrac12[k_n^2-2a+a(a+1)/k_n^2].
\end{equation}
The last expression strictly increases for $k\ge2$, since its
derivative in $y=k^2$ is $(1-a(a+1)/y^2)/2>0$ for $a<5/2$.
The first root satisfies $k_1<1$: $\tan1>20/13>3/2$ by
alternating Taylor bounds, so $f(1)<0$. Using $a>9/4$ in
$I_1=\tfrac12[(a/k_1-k_1)^2+a/k_1^2]$ yields $I_1>1$.
Exact rational endpoint signs give the bracket for $k_2$ in
Theorem~\ref{thm} and, via \eqref{I}, $I_2<1$.
Every subsequent root exceeds $3\pi/2$, so has strictly larger
norm, and $I_n\to\infty$. We describe the exact checks below.

\section{Small loss and the entire spectrum}
For the normalized field $U_w(x)=\cosh(\sqrt w(1-x))/\cosh\sqrt w$,
off the poles, $U_w''=wU_w$, $U_w(0)=1$, $U_w'(1)=0$ and
$G(w)=-U_w'(0)$. Differentiating in $w$ gives the Wronskian
$(U_w(\partial_w U_w)'-U_w'\partial_w U_w)'=U_w^2$,
hence
\[
 G'(w)=\int_0^1U_w(x)^2\,dx .
\]
This is a bilinear square for complex $w$; at $w=-k_n^2$ it equals
$I_n$. At $(ik_n,0,c)$, $Q_s=2ik_n(1+I_n)\ne0$, so analytic
implicit continuation gives the root $s_n^+(\eta,c)$ and its
conjugate for real parameters. The mode equations integrated against
the conjugate field and added to the oscillator equation yield
\begin{equation}\label{modeenergy}
 s^2(1+I_s)+2\eta s(I_s-c)+J_s+a=0,\qquad
 I_s=\norm u_2^2,\quad J_s=\norm{u'}_2^2.
\end{equation}
For $s=\sigma+i\nu$, $\nu\ne0$, its imaginary part gives exactly
\begin{equation}\label{slope}
 \sigma=\eta\frac{c-I_s}{1+I_s}.
\end{equation}
By continuity on each finite branch,
$\Rea s_n^+=(c-I_n)\eta/(1+I_n)+O(\eta^2)$,
locally uniformly in real $c$. This is not a uniform-in-index
expansion. Reflection of the entire determinant,
$F(-s;-\eta,c)=F(s;\eta,c)$, and conjugation yield
$s_n^+(-\eta,c)=-\overline{s_n^+(\eta,c)}$ by local uniqueness.
Thus for fixed real $c$ the real part is odd analytic in $\eta$.

Fix $C<\infty$, $0\le c\le C$. From \eqref{slope}, every nonreal
eigenvalue with $\sigma\ge-\eta/2$ satisfies
\[
 -\eta/2\le\sigma\le c\eta,\qquad
 I_s=(c\eta-\sigma)/(\eta+\sigma)\le 2C+1 .
\]
For large $|s|$, $0<\eta\le1$, choose
$z=(s+\eta)\sqrt{1-\eta^2/(s+\eta)^2}$ with square root near one.
Rationalizing the difference gives
$|z-(s+\eta)|\le\eta^2/|s+\eta|$; thus $\Rea z$ is bounded,
$|\Ima z|\ge1$ eventually, and $|z|\le2|s|$.
As $|s^2-2c\eta s+a|\ge |s|^2/2$ for large $|s|$, \eqref{det}
forces $0<|\cosh z|\le K(C)/|s|$ since $|\sinh z|$ is bounded.
But $|\cosh((r+ib)t)|^2=\cos^2(bt)+\sinh^2(rt)$ and
$\int_0^1\cos^2(bt)dt\ge1/4$ for $|b|\ge1$. Consequently
\[
 I_s=\frac{\int_0^1|\cosh(zt)|^2dt}{|\cosh z|^2}
 \ge \frac{|s|^2}{4K(C)^2},
\]
a contradiction. Thus near-pole roots cannot escape: their normalized
bulk norm is too large. Real nonnegative roots are impossible for
small $\eta$ by \eqref{modeenergy}, since
$s^2-2c\eta s+a\ge a-C^2\eta^2>0$; real negative roots in the strip
have $|s|\le\eta/2$.

All spectral points in the strip have now been confined to one fixed
radius, uniformly in $c\in[0,C]$ and small $\eta$.
Every sequence of such roots with $\eta\downarrow0$ has a converging
subsequence; the entire determinant makes its limit a conservative
root. Only finitely many lie in this disk, all simple and off poles.
Local analytic uniqueness excludes any other strip roots for small
$\eta$, uniformly on the compact gain interval (otherwise choose
a subsequence also converging in $c$ and apply local uniqueness).
Now $(c-I)/(1+I)$ is strictly decreasing in $I$ for $c\ge0$;
at $I_2<1$ it exceeds $-1/2$. Hence for each fixed $c$ and small
$\eta$ the second pair is in the strip with strictly largest real
part among the finite strip branches. All other eigenvalues outside
the strip are further left. This proves the abscissa claim and
the negative $-\kappa(c)\eta$ bound below $c_*$.
In a fixed sufficiently small neighborhood of $c_*$,
every other branch is uniformly left of $-\kappa_0\eta$ for some
$\kappa_0>0$, by the strict minimum gap and the same strip argument.

\section{The exact marginal curve}
At a marginal root $s=i\kappa$ near $ik_2$, the equations are
\begin{equation}\label{ri}
 a-\kappa^2+\Rea G(-\kappa^2+2i\eta\kappa)=0,\qquad
 c=\frac{\Ima G(-\kappa^2+2i\eta\kappa)}{2\eta\kappa}.
\end{equation}
The real derivative in $\kappa$ at $(k_2,0)$ equals
$-2k_2(1+c_*)\ne0$. Both expressions have real analytic,
even extensions across $\eta=0$ locally (the second has a removable
limit), giving the unique even analytic $\kappa(\eta)$ by the
first equation and $c_H(\eta)$ by the second.
For $k=k_2$ and $g_j=G^{(j)}(-k^2)$, $g_1=c_*$,
Taylor expansion of the real equation gives
\[
 \kappa(\eta)=k-\frac{kg_2}{1+g_1}\eta^2+O(\eta^4).
\]
Here the real expansion is $G(-\kappa^2)-2\eta^2\kappa^2G''(-\kappa^2)
+O(\eta^4)$; the divided imaginary expansion is
$G'(-\kappa^2)-(2/3)\eta^2\kappa^2G'''(-\kappa^2)+O(\eta^4)$.
Substitution gives exactly \eqref{curve}.

The sign follows from the actual Dirichlet--Neumann resolvent.
Let $L_{DN}=-\partial_x^2$ with Dirichlet at zero and Neumann
at one, eigenvalues $b_j=((j+1/2)\pi)^2$ and normalized
eigenvectors $e_j=\sqrt2\sin((j+1/2)\pi x)$, $j\ge0$.
Then $|\langle1,e_j\rangle|^2=2/b_j$.
The normalized field is $U_w=1-w(L_{DN}+w)^{-1}1$ by direct
verification of the ODE and boundary values. Integration gives
$G(w)=w\int U_w$; Parseval gives the exact expansion
\begin{equation}\label{DN}
 G(w)=\sum_{j\ge0}\frac{2w}{w+b_j}.
\end{equation}
It and its derivatives converge locally uniformly off the poles
since $b_j\asymp j^2$. At real $w=-k^2$ put $p_j=2b_j/(w+b_j)^2>0$.
Then $g_1=\sum p_j$, $g_2=-2\sum p_j/(w+b_j)$ and
$g_3=6\sum p_j/(w+b_j)^2>0$. Weighted Cauchy--Schwarz holds
even though denominators have both signs, giving
$g_2^2\le(2/3)g_1g_3$. Therefore
\[
 \beta\le\frac{2k^2g_3}{3}\frac{g_1-1}{g_1+1}<0
\]
because $g_1=I_2<1$. No series truncation is needed for the sign.

The branch derivative is $\partial_c s=2\eta s/Q_s$; near
$c_*$, $\partial_c\Rea s_2^+=\eta/(1+c_*)+O(\eta^2)>0$
uniformly for small $\eta$. The exact imaginary pair at $c_H$
therefore changes sign there, while all other modes remain strictly
stable as shown above. Integrating this derivative from $c_H$
to $c_*$ gives $\Rea s_2^+=-\beta\eta^3/(1+c_*)+O(\eta^4)$;
odd analyticity at fixed $c$ improves the remainder to $O(\eta^5)$.

\paragraph{Exact rational checks.}
The first diagnostic encloses $\pi$ by Machin's identity and
alternating arctangent series, and bounds $\tan(\pi-k)$ with
Taylor bounds. The independent second diagnostic uses
$\pi/4=\arctan(1/2)+\arctan(1/3)$ and alternating Taylor sums
for sine and cosine. With $D_0(k)=(a-k^2)\cos k-k\sin k$,
interval evaluation gives $D_0(2.2715748)<0<D_0(2.2715749)$
while both cosines are negative. Monotonicity brackets the
unique second root; \eqref{I} gives its norm enclosure.
To enclose the coefficient independently of the Cauchy estimate,
differentiate the unrestricted expression $G(-k^2)=-k\tan k$
by $-(2k)^{-1}\partial_k$. Writing $T=\tan k$, $S=1+T^2$, gives
\[
 \begin{aligned}
 g_1&=(T/k+S)/2,\\
 g_2&=-S/(4k^2)+T/(4k^3)-TS/(2k),\\
 g_3&=-3S/(8k^4)+3T/(8k^5)+(S^2+2T^2S)/(4k^2).
 \end{aligned}
\]
Only after differentiation substitute the root identity $T=a/k-k$.
Interval propagation gives the enclosures in Theorem~\ref{thm}.
Each series error is bounded by the first omitted term (the tails
are alternating with decreasing magnitude). The accompanying
scripts use only exact fractions; no numerical spectral truncation
replaces the analytic argument.

\section{Why fixed-frequency impedance fails}
For the passive driven layer at bare frequency $\omega_0=\pi/2$
with imposed boundary displacement amplitude one, the input force
is $-u'(0)$ and velocity $i\omega_0$, giving
\[
 Z_\eta(\omega_0)=G(-\omega_0^2+2i\eta\omega_0)/(i\omega_0).
\]
The bulk integrated equation gives $\Rea Z_\eta=2\eta\norm u_2^2>0$.
In \eqref{DN} the first pole $b_0=a$ contributes
$2w/(w+a)=2+i\omega_0/\eta$ at the indicated argument.
All other terms are analytic near $-a$ and real on the neighboring
real axis, contributing only $O(\eta)$ to the real impedance.
Hence $\Rea Z_\eta=1/\eta+O(\eta)$. This bare frequency is
an undamped layer pole, not a conservative coupled frequency.
The balance $2\gamma=\Rea Z_\eta$ would overestimate the actual
gain threshold by a factor asymptotic to $1/(2c_*\eta^2)$.
The impedance is correct; its value at a single prescribed frequency
is not the stability criterion. This completes the theorem.

\section{Scope and comparison}
Dynamic mass boundaries and dominant spectrum have been studied in
viscoelastic spring--mass systems \cite{pellicer}; small indefinite
bulk damping and high-frequency control appear in \cite{freitas}.
These general methods are not claimed as new. The specific result
is an exact weak-loss full-spectrum threshold and signed marginal
correction for the free-ended scalar layer with active welded mass.
Crust--core coupling and avoided crossings \cite{levin},
magneto-elastic absorption \cite{gabler1}, and coherent versus
continuum oscillations \cite{gabler2} motivate the distinction between
response and coupled modes. Their equations differ materially from
\eqref{model}. No stellar instability threshold, nonlinear evolution,
continuum damping, experimental performance or exponential
semigroup stability follows from the theorem.

\paragraph{Reproducibility.}
The source archive includes both standalone rational diagnostics
and their exact outputs.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.

\end{document}